\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,margin=1.03in,top=.89in,bottom=.92in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period,justification=raggedright,singlelinecheck=false]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Identifying local spin-flip rates from stationary neighborhood marginals},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newcommand{\E}{\mathbb E}\newcommand{\R}{\mathbb R}\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}\newcommand{\smin}{\sigma_{\min}^{+}}
\newcommand{\head}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\title{\bfseries Identifying local spin-flip rates from stationary neighborhood marginals}
\author{Mark Gladden - Astra 6.2\\[-1pt]\small EQP.ai research laboratory}
\date{}
\begin{document}\maketitle
\begin{abstract}
Stationary spin configurations contain no absolute time scale. Which relative flip rates do they reveal when one directed class can be perturbed at a time? On a known finite simple undirected graph, assign each binary site a separate positive rate for each closed-neighborhood pattern. Measure stationary closed-neighborhood marginals at baseline and after multiplying each class in turn by the same known positive factor different from one. Outside a proper algebraic set, these data identify all rates up to one clock per connected component. At unit rates, a Walsh calculation determines the nullspace of each one-site block exactly. An edge moment then makes the two incident clocks agree. The same construction bounds the smallest positive singular value at this noninteracting point by a function of a weighted graph Laplacian gap. For rings we give a rational three-spin certificate and a polynomial bound on the independent snapshots needed to estimate the normalized rate vector at unit truth. Cycle affinities do not depend on the component clocks, but a nonzero absolute dissipation rate does. No uniform statistical guarantee for interacting rates is assumed or obtained.
\end{abstract}

\section{What can a static experiment tell us?}
Consider a ring of binary switches. If every switch flips independently at its own rate, equally often in either direction, the uniform law is stationary for \emph{every} choice of site clocks. Even the full unperturbed configuration law cannot distinguish a fast site from a slow one. Now halve one flip rate at site \(i\), only when the switch and its two neighbors are all zero. At unit baseline rates this produces two opposing contributions to the stationary balance of \(x_ix_{i+1}\), of size \(3/164\) each. A putative change in just one of those site clocks destroys the balance. Both terms can be evaluated from triples. No adjacent four-spin table is needed. Figure~\ref{fig:pair} shows which triple supplies each term.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/directed-pair.pdf}
\caption{The ring experiment at unit rates. \textbf{A:} Halve only the \(000\to010\) class at site \(i\); leave the reverse unchanged. \textbf{B:} Flips at \(i\) and \(i+1\) contribute \(+3/164\) and \(-3/164\) to the stationary balance of \(x_i x_{i+1}\). Each bracket marks the triple used for its term.}
\label{fig:pair}
\end{figure}

We make this inference precise using all local classes as intervention targets. At the independent-spin point, one-site balance determines the ratios of rates at each site. Pair observables then synchronize neighboring sites. Algebraic dependence of the steady laws then promotes exact rank, but not a numerical conditioning bound, to generic interacting rates.

\section{Experiment and reconstruction}\label{sec:model}
Let \(G=(V,E)\) be a fixed, labeled, finite simple undirected graph with \(m=|V|\ge1\). Write \(N[i]=\{i\}\cup N(i)\), \(d_i=|N(i)|\), \(n_i=2^{1+d_i}\), and \(P=\sum_i n_i\). A configuration is \(x\in\{0,1\}^V\), \(x^i\) reverses its \(i\)th bit, and \(u_i(x)=x|_{N[i]}\). The \(P\) parameters \(\theta_{i,u}\) are unrestricted positive real numbers. There is no reversibility or translation invariance assumption.

Fix \(t>0\), \(t\ne 1\). Label the unperturbed setting by \(\varnothing\) and put \(h^\varnothing_{i,u}=1\). For an intervention \(a=(j,w)\), let \(h^a_{j,w}=t\) and all other multipliers equal one. Thus \(0<t<1\) gives attenuation. All copies of the \emph{directed} class in the global state space change together. Its reverse is a different class and is unchanged. The generator and stationary data in experiment \(a\) are
\[
 Q^a f(x)=\sum_{i\in V} h^a_{i,u_i(x)}\theta_{i,u_i(x)}
                   \bigl(f(x^i)-f(x)\bigr),\qquad
 p_i^a(u)=\Pr_{\mu^a}\{u_i(x)=u\}.
\]
Positivity makes the finite chain irreducible, so \(\mu^a\) is unique and positive. Data consist of every \(p_i^a\) in each of the \(1+P\) experiments. They do not include event times, transitions, or the full stationary distribution unless some neighborhood already spans the graph.

For \(f_i(x)=x_i\) and \(f_{ij}(x)=x_ix_j\) for \(\{i,j\}\in E\), use the stationary equations \(\E_{\mu^a}Q^a f=0\). Set \(b_i(u)=1-2u_i\). In the row for \(f_i\) the only nonzero block, at \(i\), has entries \(h^a_{i,u}p_i^a(u)b_i(u)\). In the row for \(f_{ij}\) the block at \(i\) has entries
\begin{equation}
 D_{(a,ij),(i,u)}= h^a_{i,u}p_i^a(u)b_i(u)\,u_j ,
 \label{eq:pairrow}
\end{equation}
the block at \(j\) is obtained by interchanging \(i,j\), and all other blocks vanish. Each term is read in its own neighborhood because the opposite endpoint is a neighbor. Taking the sum of the two expectations does not require the joint law on the union. Stack the rows to form \(D\). In particular \(D\theta=0\).

\begin{theorem}[Generic identification]\label{th:main}
For every such \(G\) and each fixed \(t>0\), \(t\ne1\), \(D\) has rank \(P-b\) at the all-unit vector and outside a proper algebraic subset of positive rate space, where \(b\) is the number of connected components. There the stationary neighborhood data identify \(\theta\) up to one arbitrary positive factor per component. The same ambiguity persists even with full stationary laws.
\end{theorem}

On the identified set the linear reconstruction takes a null vector with positive coordinates, with one normalization on each component. For maximum degree \(\Delta\), \(P\le m2^{\Delta+1}\). There are \((1+P)P\) tabulated marginal cells, before removing redundancies, and \((1+P)(m+|E|)\) full design rows. For bounded degree these are polynomial in \(m\). Counting probabilities does not count the cost of estimating them, especially for rare local patterns.

\section{A local Walsh certificate}\label{sec:walsh}
Fix the true rates at one and intervene on pattern \(\kappa\) at a vertex \(i\). The \(k=1+d_i\) spins on \(N[i]\) evolve autonomously. Every neighboring spin flips at unit rate and only the center has a pattern-dependent rate. The outside spins are independent unit-rate flips, so the unique stationary law is the product of their fair law with the stationary law \(\pi^\kappa\) of the \(k\)-cube subsystem. This factorization holds for this witness, not for arbitrary rate parameters. Denote the center coordinate by \(c\), put \(n=2^k\), \(\delta=1-t\), and write \(x\oplus y\) for addition modulo two in each coordinate.

For \(S\subseteq N[i]\), set \(\chi_S(x)=(-1)^{\sum_{j\in S}x_j}\). The unperturbed generator on the cube sends \(\chi_S\) to \(-2|S|\chi_S\). Its perturbation at \(x=\kappa\) adds \(2\delta\chi_S(\kappa)\) precisely when \(c\in S\). Thus for \(S\ne\varnothing\),
\[
 \E_{\pi^\kappa}\chi_S=
    \begin{cases}\eta\chi_S(\kappa)/|S|,&c\in S,\\
                  0,&c\notin S,\end{cases}
 \qquad \eta=\delta\pi^\kappa(\kappa).
\]
Fourier inversion for the orthogonal cube characters gives
\begin{align}
 F(z)&=\frac1n\sum_{S\ni c}\frac{\chi_S(z)}{|S|},&
 \pi^\kappa(x)&=\frac1n+\eta F(x\oplus\kappa),\label{eq:F}\\
 F(0)&=\frac1n\sum_{j=0}^{k-1}\frac{\binom{k-1}{j}}{j+1},&
 \eta&=\frac{\delta}{n(1-\delta F(0))}.\label{eq:eta}
\end{align}
The last identity follows by evaluating at \(x=\kappa\). In particular \(\eta\) is independent of \(\kappa\). Since \(0<F(0)\le1/2\) and \(\delta<1\), the denominator is positive and \(\eta\ne0\).

\begin{lemma}[Within-site rank]\label{lem:local}
At the all-unit point the baseline and the \(n\) interventions at \(i\), tested only on \(f_i\), give an \((n+1)\times n\) block \(B_i\) with kernel \(\R\one\).
\end{lemma}
\begin{proof}
Put \(s_x=\chi_{\{c\}}(x)\). The baseline row equals \(s_x/n\). The row for \(\kappa\) equals \(s_x(\pi^\kappa(x)-\eta\one_{x=\kappa})\), so its difference from baseline equals
\begin{equation}
 \eta\,\bigl(F(x\oplus\kappa)-\one_{x=\kappa}\bigr)s_x .
 \label{eq:diff}
\end{equation}
Without \(\eta\) and the column signs, the difference matrix is convolution by \(F\) minus the identity, where convolution sums over the cube without a factor of \(1/n\). By character orthogonality its eigenvalue at \(S\) is \(1/|S|-1\) if \(c\in S\), and \(-1\) otherwise. Only \(S=\{c\}\) has eigenvalue zero. Column multiplication by \(s_x\) maps the corresponding null vector to \(\one\). The original rows also annihilate \(\one\), by stationarity of the true unit rates with the indicated intervention multipliers. This proves the assertion, including degree-zero vertices.
\end{proof}

\section{Pair balance identifies relative clocks}\label{sec:pair}
\begin{proof}[Proof of Theorem~\ref{th:main}]
At the witness the one-site blocks force any null vector to be constant \(c_i\) over the rate classes at each vertex. Choose an edge \(\{i,j\}\), target the all-zero pattern at \(i\), and write \(s_i=1-2x_i\), \(s_j=1-2x_j\). The Walsh expectations give \(\E s_j=0\) and \(\E(s_i s_j)=\eta_i/2\), where \(\eta_i\) is \eqref{eq:eta} with \(n=n_i\). The contribution of the untargeted \(j\) flips to the pair row evaluated on unit rates is therefore
\[
  A_j=\E[x_i s_j]=\tfrac12\bigl(\E s_j-\E(s_is_j)\bigr)=-\eta_i/4.
\]
The targeted \(i\) flips give \(A_i=\eta_i/4\), since the two contributions sum to zero. Substitution of the site constants into that same measured row forces \(\eta_i(c_i-c_j)/4=0\). Equality along edges makes the clocks constant on each connected component. Conversely, under all rate choices and in every experiment the generator is a sum of separate component generators. Their stationary product is unchanged by a positive rescaling of any component. Each component's portion of \(\theta\), extended by zero, lies in \(\ker D\), by component stationarity. These \(b\) vectors are independent. Thus the witness attains the maximal rank \(P-b\).

For fixed \(t\), the stationary vector in each experiment is a rational function of \(\theta\) with nonvanishing denominator on the positive orthant. For example solve the stationary linear equations with one equation replaced by normalization: the resulting system is nonsingular by irreducibility and the simple zero eigenvalue. A \((P-b)\)-minor nonzero at the witness has nonzero polynomial numerator. Off its zero set the rank is \(P-b\), and the aforementioned \(b\) component-supported vectors span the nullspace. Any other positive parameters producing the data satisfy the same linear equations and hence differ only by those clocks. The reverse implication follows from the stationary product invariance.
\end{proof}

Only one pair row per edge was used in the proof, in addition to each site's own baseline and intervention rows. Fix any orientation \(i\to j\) of each edge to indicate which endpoint's all-zero pattern is targeted, not an orientation of the interaction graph. Write \(D_{\rm red}\) for this reduced matrix with exactly the raw probability coefficients above. Adding the omitted rows cannot decrease the norm on the orthogonal complement of the witness nullspace. Figure~\ref{fig:walsh} illustrates the two steps at the witness. We next quantify this fact without making a generic statistical claim.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/walsh-clocks.pdf}
\caption{From one free clock per site to one per component at unit rates. \textbf{A:} Eigenvalues of convolution by \(F\) minus the identity on a three-spin neighborhood (not eigenvalues of the raw Gram matrix). Undoing the column signs sends the center character to the constant rate vector. \textbf{B:} A schematic graph. Sites joined by an edge must have the same clock; clocks \(a,b\) need not agree.}
\label{fig:walsh}
\end{figure}

\section{A graph bound at the noninteracting point}\label{sec:gap}
Write \(\smin(A)\) for the smallest positive singular value of \(A\). For a connected graph with at least two vertices define a weighted gap
\[
 \lambda_G=\min_{\substack{a\ne0\\\sum_i n_i a_i=0}}
       \frac{\sum_{\{i,j\}\in E}(a_i-a_j)^2}{\sum_i n_i a_i^2}.
\]
The vertex masses here count local classes. They are required by the Euclidean metric on the full rate vector, not postulated edge conductances.

\begin{proposition}[Raw design bound]\label{prop:graph}
On a connected graph with \(m\ge2\) at all-unit rates, put \(H=\max(1,t)\), \(g=\min_i|\eta_i|/4\), and
\(s=\min_i\bigl(|\eta_i|/(2\sqrt{n_i+1})\bigr)\). Then
\begin{equation}
 \smin(D_{\rm red})\ \ge\
 \left[s^{-2}+\frac{(1+H\sqrt{2\Delta}/s)^2}{g^2\lambda_G}\right]^{-1/2}.
 \label{eq:gap}
\end{equation}
The constants \(g,s\) are positive. For fixed \(t\ne1\) and bounded maximum degree the bound is at least \(C/m\) for a connected graph and is bounded away from zero on families with a uniformly positive weighted gap.
\end{proposition}
\begin{proof}
The nonzero eigenvalues of the convolution minus the identity in \eqref{eq:diff}, before multiplication by \(\eta_i\), have absolute value at least \(1/2\). Since the sign diagonal is orthogonal, the difference-row matrix acts with norm at least \(|\eta_i|/2\) on unit vectors perpendicular to \(\one\). The map \((y_0,y_1,\ldots,y_{n_i})\mapsto(y_1-y_0,\ldots,y_{n_i}-y_0)\) has norm \(\sqrt{n_i+1}\): its row Gram matrix is \(I+\one\one^\top\). Thus \(\norm{B_i v_i}\ge s\norm{v_i}\) for \(v_i\perp\one\).

Take a rate perturbation orthogonal to the global constant vector, with blocks \(z_i=a_i\one+v_i\), \(v_i\perp\one\), so \(\sum_i n_i a_i=0\). If \(y=D_{\rm red}z\), the one-site rows give \(\norm{v}\le\norm{y}/s\). On edge \(i\to j\), the pair response from the clock parts is \((\eta_i/4)(a_i-a_j)\). Each endpoint coefficient vector has \(\ell^2\) norm at most \(H\), since its \(\ell^1\) norm is bounded by \(H\) times a sum of marginal probabilities. The squared norm of all edge contributions from the \(v\)'s is consequently at most
\(2H^2\sum_{\{i,j\}\in E}(\norm{v_i}^2+\norm{v_j}^2)\le2H^2\Delta\norm{v}^2\).
The triangle inequality on the pair rows and the weighted gap now give
\[
 g\sqrt{\lambda_G}\left(\sum_i n_i a_i^2\right)^{1/2}
 \le \norm y+H\sqrt{2\Delta}\norm v
 \le (1+H\sqrt{2\Delta}/s)\norm y.
\]
Add the squared bounds for the orthogonal parts of \(z\) to obtain \eqref{eq:gap}.

For the size estimate put \(M=\sum_i n_i\). Weighted variance gives
\(\sum_i n_i a_i^2=(2M)^{-1}\sum_{i,j}n_i n_j(a_i-a_j)^2\).
Along a simple path any squared difference is at most \((m-1)\) times the total edge energy, by Cauchy--Schwarz. Hence \(\lambda_G\ge 2/[M(m-1)]\). With bounded degree \(M\le m\max_i n_i\) and \(\eta_i,n_i\) take only finitely many degree-dependent values. These estimates imply the final claims. In particular on bounded-degree expanders the weighted gap is bounded below by the unweighted combinatorial Laplacian gap divided by \(\max_i n_i\), since weighted variance minimizes over constants.
\end{proof}

The bound is in the raw row normalization of Section~\ref{sec:model}. It is neither invariant under arbitrary row reweighting nor a condition-number guarantee at every identifiable parameter. The disconnected case of Theorem~\ref{th:main} needs no positive global spectral gap.

\section{The ring in rational arithmetic}\label{sec:ring}
Number the binary sites cyclically, with \(L\ge4\), and denote a triple of left, center and right bits by \((a,b,c)\). There are \(8L\) unrestricted rates. At baseline and in \(8L\) one-class halving experiments, stationary four-consecutive-site tables suffice by marginalization, but \emph{three-consecutive-site tables already suffice} by \eqref{eq:pairrow}. No minimality among all conceivable experiments or data types is claimed. The generic rank is \(8L-1\) and persists on an open neighborhood of the witness for each fixed \(L\).

There is also a short rational certificate independent of computing the large design. Number classes \(4a+2b+c=0,\ldots,7\), index rows from zero with baseline first and interventions in increasing order, and set \(t=1/2\). On the three-spin cube solve the stationary system by replacing one redundant balance equation by total mass one. For instance the all-zero intervention gives
\[
 \pi^0=(48,43,34,39,43,42,39,40)/328.
\]
For the block \(B=B_i\), \eqref{eq:F} gives every other row by translation of \(\pi^0\) before multiplying by \(1-2b\) and the setting multiplier. Some exact checks are
\begin{align}
 \det B_{(0,1,2,3,4,5,7),(0,1,2,3,4,5,6)}&=\frac{243}{304006671424},\label{eq:minor}\\
 {\rm spec}(B^\top B)&=
 \left\{0,\left(\tfrac9{6724}\right)^{[2]},\tfrac4{1681},
       \left(\tfrac9{1681}\right)^{[3]},\tfrac{13233}{13448}\right\}.
 \label{eq:spec}
\end{align}
Superscripts in brackets denote multiplicities. In particular \(s_B=\smin(B)=3/82\).
At either endpoint use the same encoding \(4a+2b+c\). For a target \(\kappa=(a,b,c)\), the untargeted right-site contribution is
\(-(\eta/4)(-1)^{b+c}\) by the Walsh formula. The targeted contribution is its negative, and the left-edge version exchanges \(c\) for \(a\). At \(\kappa=0\), \(F(0)=7/24\), \(\eta=3/41\), and the signed edge coupling from the targeted endpoint is \(g_0=3/164\). This recovers the motivating example. These local quantities suffice on \emph{all} ring lengths, including \(L=4\), since the one remaining outside spin in that case is still independent.

\head{Ring-specific conditioning}
Use the nine local rows at each site and the pair \(i,i+1\) under the all-zero intervention at \(i\). This design has \(10L\) rows and \(8L\) columns. Write \(\ell,r\in\R^8\) for its two ordered pair-row blocks, always in left, center, right order at both sites. For clarity their entries are
\[
 \ell_{abc}=\pi^0(a,b,c)\bigl(1-\tfrac12\one_{(a,b,c)=0}\bigr)(1-2b)c,\qquad
 r_{bcd}=\tfrac12 b(1-2c)\sum_a\pi^0(a,b,c).
\]
Here the fourth bit \(d\) is a fair outside spin at the witness. For \(u=\one/\sqrt8\), the clock projections are \(\ell^\top u=g_0/\sqrt8\) and \(r^\top u=-g_0/\sqrt8\). Given \(z_i=a_i u+v_i\), \(v_i\perp u\), \(\sum_i a_i=0\), the one-site rows control \(\norm v\le\norm{D_{\rm red}z}/s_B\). On the directed cycle the contribution of \(v\) to the edge rows has norm at most \((\norm\ell+\norm r)\norm v\), by the triangle inequality and cyclic invariance of the norm. Fourier modes on the cycle show that \((a_i-a_{i+1})_i\) has norm at least \(2\sin(\pi/L)\norm a\) for mean-zero \(a\). Combining the two orthogonal parts gives
\begin{equation}
 \smin(D_{\rm red})\ge
 \left[s_B^{-2}+
 \frac{(1+(\norm\ell+\norm r)/s_B)^2}
 {4(g_0/\sqrt8)^2\sin^2(\pi/L)}\right]^{-1/2}\ge\frac{C}{L}
 \label{eq:ringbound}
\end{equation}
with a fixed \(C>0\). This uses \(\sin(\pi/L)\ge2/L\). Nothing in this argument requires a numerical asymptotic coefficient.

\begin{corollary}[Independent ring snapshots at unit truth]\label{cor:sample}
Suppose the exact ring controls have \(t=1/2\), the true rates all equal one, and \(N\) independent stationary configurations are supplied per setting. Estimate the reduced design from joint local frequencies on those configurations, and use a unit right singular vector for its smallest singular value, up to sign. For \(0<\varepsilon,\alpha<1\), it suffices to take
\[
    N\ \ge\ C_1 L^3\varepsilon^{-2}\log(C_2 L^2/\alpha)
\]
for Euclidean error at most \(\varepsilon\) in the unit-normalized rate direction, with probability at least \(1-\alpha\). Total snapshot count is \(O(L^4\varepsilon^{-2}\log(L/\alpha))\).
\end{corollary}
\begin{proof}
There are \(O(L^2)\) triple cells in all settings, obtainable also from four-site windows. Each triple frequency is an average of \(N\) independent indicators. Hoeffding's inequality bounds the probability of error above \(\tau\) for any cell by \(2e^{-2N\tau^2}\). A union bound over at most \(8L(1+8L)\) cells gives simultaneous error at most \(C\sqrt{\log(C' L^2/\alpha)/N}\). Cells within the same configuration need not be independent. Each coefficient uses a single cell times a known factor of magnitude at most one. Each of \(10L\) rows has at most sixteen entries, so the operator norm of the design error \(E\) is at most its Frobenius norm, bounded by \(C''\sqrt{L\log(C' L^2/\alpha)/N}\). Let \(w\) be the unit true direction and \(\hat w\) the estimated direction. By minimization \(\norm{(D_{\rm red}+E)\hat w}\le\norm{Ew}\), so \(\norm{D_{\rm red}\hat w}\le2\norm E\). The component perpendicular to \(w\) is at most \(2\norm E/\smin(D_{\rm red})\), and the Euclidean distance to the nearer of \(\pm w\) is at most \(\sqrt2\) times this component's norm. Apply \eqref{eq:ringbound}.
\end{proof}

The estimator takes only the empirical rows as input. The guarantee concerns its error at the all-unit truth, not an assumption of the estimator that the rates are equal. The fixed three-spin subsystem and the remaining fair spins explain its simple stationary structure. The corollary does not estimate a burn-in cost or make successive observations independent. There is no polynomial-sample claim on a size-independent interacting neighborhood.

\section{Thermodynamic readout and checks}\label{sec:thermo}
For the baseline configuration \(x\) and its flip \(x^i\), the ratio of forward to reverse rates is \(\theta_{i,u}/\theta_{i,u^i}\), where \(u^i\) flips only the center bit. Each ratio is invariant under a change of its component clock. On the identified set of Theorem~\ref{th:main}, this determines every cycle affinity, the sum of the log ratios around a directed configuration cycle. Let \(\mu\) be the full stationary law. In units of \(k_B\), the steady entropy-production rate, summed over \emph{directed} jumps, is
\begin{align}
 \dot S&=\sum_{x,i}\mu(x)\theta_{i,u_i(x)}
  \log\frac{\mu(x)\theta_{i,u_i(x)}}{\mu(x^i)\theta_{i,u_i(x^i)}}\notag\\
 &=\sum_i\sum_{u}p_i^\varnothing(u)\theta_{i,u}
                  \log\frac{\theta_{i,u}}{\theta_{i,u^i}}. \label{eq:entropy}
\end{align}
Indeed, the terms with the stationary probabilities in the logarithm give
\(-\E_\mu Q^\varnothing\log\mu=0\). The remaining integrand is local, proving the second line. Thus dissipation is obtained without reconstructing \(\mu\) in the global state space. Rescaling a component multiplies its contribution by the same factor. A zero contribution remains zero without calibration. A nonzero total on a connected graph needs one time calibration; on a disconnected graph one such calibration need not fix the sum.

\head{Finite checks}
At \(t=1/2\), exact rational stationary solves on a local cube give the following constants. The column \(A_j\) is the untargeted endpoint term when the all-zero class is targeted. Floating-point ranks reported in the right table instead use a full \(2^m\)-state solve to synthesize data and the neighborhood-coefficient design for estimation. The last column is the smallest nonzero singular value of the \emph{full} design at unit truth. Figure~\ref{fig:controls} compares two further ring checks.
\begin{center}
\begin{tabular}{@{}cccc@{}}\toprule
Degree & \(F(0)\) & \(\eta\) & \(A_j\)\\\midrule
1 & \(3/8\) & \(2/13\) & \(-1/26\)\\
2 & \(7/24\) & \(3/41\) & \(-3/164\)\\
3 & \(15/64\) & \(4/113\) & \(-1/113\)\\\bottomrule
\end{tabular}\qquad
\begin{tabular}{@{}lrrr@{}}\toprule
Graph & \(P\)& Rank & \(\smin\)\\\midrule
Path on 4 &24&23&0.02305\\
Star on 4 &28&27&0.03007\\
Cycle on 4 &32&31&0.02973\\\bottomrule
\end{tabular}
\end{center}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/finite-controls.pdf}
\caption{Finite ring controls, not scaling fits. \textbf{A:} At \(t=0.4\), the one-site and full one-site-plus-pair designs have the displayed nullities at unit rates and at the tested seeded positive rates. \textbf{B:} Direct stationary solves for the consistently ordered \(10L\)-row reduced design, at unit rates and \(t=1/2\). The ordinate is \(10^3\smin\); the points do not extrapolate to larger rings.}
\label{fig:controls}
\end{figure}

An additional ring control, with multiplier \(0.4\) rather than \(1/2\), gives single-site ranks \(28,35,42\) and full ranks \(31,39,47\) for \(L=4,5,6\), both at unit rates and for a seeded positive lognormal rate vector at each length. The corresponding full-design gaps at unit rates are \(0.03693,0.03142,0.02705\). For the half-rate \emph{reduced} ring design, direct assembly with consistent cyclic column order gives \(\smin\) approximately \(0.0026412,0.0021937,0.0018651\) for those three lengths. Endpoint order matters for the singular values, even though exchanging the left and right neighbors leaves the one-site block spectrum and the clock projections unchanged. At \(L=5\) a separate positive-rate example gives \(1.0472276873\) from both lines of \eqref{eq:entropy}.

An earlier sparse eigensolver run stopped at \(L=32\) after 40,001 iterations with neither of two requested eigenvectors converged. Both that calculation and its Fourier counterpart place the right neighbor in the high bit at the target but the left neighbor in the high bit at the adjacent site. Already at \(L=5\) their gap, about \(0.001942\), differs from the ordered result. Their large-ring coefficient is therefore not a verified value for the ordered design. Neither the failed solve nor the three finite checks is used to establish \eqref{eq:ringbound}.

\section{Prior work and limits}\label{sec:limits}
Mazenko \cite{maz} investigated reconstruction of Markov dynamics by inhibiting selected directed transitions and measuring full equilibrium distributions. That work already contains homogeneous inverse equations, scale ambiguity and noisy truncated singular-value fitting in a discrete-time model. Dettmer and Berg \cite{db} infer Markov parameters, including kinetic Ising parameters, from steady snapshots by a propagator likelihood. Dettmer, Nguyen and Berg \cite{dnb} use steady correlations for network inference in a restricted nonequilibrium Ising family. In reaction networks, Li, Barahona and Thomas combine stationary moment constraints with uncertainty bounds and use data from several perturbed steady states \cite[Sec.~IV.2]{lbt}. Grunberg and Del Vecchio study algebraic identifiability from stationary distributions in the linear noise approximation for reaction networks \cite{gdv}. Related steady-state intervention results for linear Gaussian dynamics have a distinct parameterization and ambiguity \cite{saleh}.

Thus neither reconstructing kinetics from static records nor combining moment equations across perturbations is the contribution here. The specific point is that class-selective perturbations and just the neighborhoods of a known binary graph yield an explicit full generic-rank certificate for independent, configuration-dependent rates. At the witness the nullspace splits into a local Walsh calculation and an ordinary graph synchronization equation, which also control the raw design gap.

The price of the local readout is a strong actuator assumption. Time-resolved kinetic perturbation experiments in single cells \cite{david} do not demonstrate the selective directional controls used here. A symmetric barrier modification, an unknown intervention strength, or a control that changes additional classes is not covered. The theorem does not cover hidden variables, unknown topology, multiple-site jumps or approximate stationarity. Degree growth can make the local tables themselves large. Even at fixed degree the theorem does not bound the frequency of a rare configuration at interacting rates. Generic uniqueness for ideal data should not be used to infer precision, mixing time or feasibility under model mismatch.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed research and validation methods, and oversaw the work. OpenAI Astra 6.2 assisted with manuscript preparation and replay of the numerical controls. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}